\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,xcolor}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{link}{HTML}{1F4E79}
\usepackage[colorlinks,allcolors=link]{hyperref}
\hypersetup{pdftitle={The local cost of improving P-MinHash},pdfauthor={Ryan Saklad}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\laws}{\mathcal P}
\newcommand{\labels}{\mathcal X}
\newcommand{\pr}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\pos}[1]{\bigl(#1\bigr)_+}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[1]
\title{\vspace{-2em}The local cost of improving P-MinHash}
\author{Ryan Saklad}
\date{December 2026\vspace{-.7em}}
\begin{document}
\maketitle

\begin{abstract}
\noindent
Two parties sample from distributions on the same finite set using a common
source of randomness. They agree with a known probability under P-MinHash.
Suppose we want more agreement on one pair $p,q$. How much agreement must
we give up on other pairs that use $p$ or $q$? Prescribe small nonnegative
increases in the probabilities of agreeing at individual labels. Group the
labels by equal likelihood ratio $p_i/q_i$. If the increases sum to $W$ and
the largest group receives $M$, the smallest possible worst loss is
$(M-W/2)_+$. The formula holds whenever the total gain is small enough
and is assigned to nonextreme ratios. One sampler attains it against all third
distributions at once. For lower-bound targets we determine when and how
much extra agreement can replace a loss. A gain can leave
every comparison involving either original distribution unharmed exactly
when the pair has at least four distinct likelihood ratios. The proof
combines an inequality for three coupled draws with a characterization
of the tight constraints in a finite transportation problem.
\end{abstract}

\section{Which comparisons must lose?}\label{sec:start}

Suppose two programs must draw an item apiece. Each knows its own
distribution. They share a random seed and cannot communicate.
The same program must work for every input distribution. Two particular
distributions $p$ and $q$ occur often, so the designer would like to make
their outputs coincide more often. Can this be done without making
\emph{any} comparison involving $p$ or $q$ worse?

Take as the benchmark the shared exponential clocks of P-MinHash.
For four items, consider these two examples with $q$ uniform. In each
case require an extra probability $t$ of agreement at item 2 and another
$t$ at item 3, keeping the remaining agreement probabilities at the
chosen pair fixed.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
$p$ & Ratios $p_i/q_i$ & Least worst loss for small $t>0$\\
\midrule
$(.40,.25,.25,.10)$ & $(1.6,1,1,.4)$ & $t$\\
$(.40,.30,.20,.10)$ & $(1.6,1.2,.8,.4)$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
The difference can persist when the two input pairs are arbitrarily close.
In the second row the requested gains are divided evenly between two
distinct likelihood ratios. In the first row they both belong to the
same ratio. It will be important to count all gains at a tied ratio
together.

\paragraph{The comparison with earlier results.}
Moulton and Jiang~\cite[Theorem IV.4, arXiv v2]{moulton2018} assert that
improving an individual agreement probability forces a loss on a pair
retaining one of the two inputs. They further require the third
distribution to be at least as similar to each input as the inputs are
to each other. Moulton~\cite{moultonblog2018} also states a version
starting from a gain in total agreement and requiring both similarities
to increase strictly.

There is a separate global conclusion in~\cite{moulton2018}.
A sampler improving one pair must lose on \emph{some} pair.
The distinction arises in the induction in the proof of Theorem IV.4.
After replacing $(p,q)$ by $(p,z)$, a further step that keeps $z$
may lose both $p$ and $q$.

For example, take $p=(.28,.26,.24,.22)$ and $q$ uniform.
The construction in~\cite[Appendix~O and supplementary material]{blame2026}
increases agreement at the two middle labels while protecting both
endpoints against every third law that passes the two similarity tests.
Here we ask for the least possible loss against \emph{all} third laws,
for any fixed pair and any prescribed direction of improvement.
The second row of the table shows that even without the similarity
requirement a loss need not occur at either endpoint.

Where, then, must a loss occur? On at least three labels, matching or
exceeding the benchmark on every sufficiently close pair in total
variation forces the entire reference joint law
\cite[Appendix~L, Corollary~129]{blame2026}. Thus a sampler that realizes
the gains in the second row without any endpoint loss must lose on
pairs of \emph{other} inputs arbitrarily close to one another.

\paragraph{Context.}
Correlated sampling from finite distributions using shared randomness
arose in metric labeling~\cite{kleinberg2002}, parallel
repetition~\cite{holenstein2009} and consistent weighted sampling for
weighted Jaccard similarity~\cite{manasse2010,ioffe2010}.
Shared exponential clocks appear for sets with fixed item weights in
Chum, Philbin and Zisserman~\cite[\S4.1]{chum2008} and for arbitrary
simplex points in the rounding method of Buchbinder, Naor and
Schwartz~\cite[\S3]{buchbinder2013}. They also underlie probability
Jaccard sampling~\cite{moulton2018,ertl2022} and the coupling of Angel
and Spinka~\cite[\S2.2]{angel2019}. Taking negative logarithms of
the clock times gives the Gumbel-max representation used in categorical
counterfactual models~\cite{oberst2019,lorberbom2021}.
Daliri, Musco and Suresh~\cite[p.~4]{daliri2025}
ask the global Pareto question in connection with speculative decoding,
and Rowan, Phan and Khisti~\cite{rowan2025} extend Gumbel-max coupling
to list-level speculative decoding.
Bounds for the worst pair at a prescribed total variation distance
\cite{bavarian2020,chen2026} and results for uniform distributions on
sets \cite{broder2001,kang2026} address different restrictions on the
inputs. Pairwise multi-marginal coupling~\cite{li2019} also compares
many pairs under a common joint law. Here the benchmark depends on the
entire pair, and we specify both the location and the amount of each
gain.

\section{The exact local tradeoff}\label{sec:result}

Let $\laws$ denote the probability simplex on a finite nonempty set
$\labels$. A \emph{sampler} consists of random variables $S_x$ on one
probability space, one for each $x\in\laws$, with
$\pr(S_x=i)=x_i$. We require measurability in the randomness at each
fixed input. Define
\[
 C_i(x,y)=\pr(S_x=S_y=i),\qquad
 C(x,y)=\sum_i C_i(x,y).
\]
For the reference sampler, draw independent rate-one exponential clocks
$E_i$ and, for every $x$, return the index minimizing $E_i/x_i$ over
$x_i>0$. Break ties in any fixed order. Write $J_i,J$ for its
agreement probabilities. The probability Jaccard formula
\cite[Eq.~(2) and Theorem II.1]{moulton2018} gives
\begin{equation}\label{eq:j}
 J_i(x,y)=\frac{x_i y_i}{\sum_j\max(x_j y_i,y_j x_i)}
 \quad\text{if }x_i+y_i>0,\qquad
 J(x,y)=\sum_i J_i(x,y).
\end{equation}
See also Angel and Spinka~\cite[Proposition 6]{angel2019} and
Lorberbom et al.~\cite[Proposition 1]{lorberbom2021}.
Set $J_i=0$ at a common zero. Each $J_i$ is continuous there since it
is bounded by $\min(x_i,y_i)$.

Fix two laws $p,q$. Ignore their common zero coordinates when ordering the
labels, but allow every law $z\in\laws$ in comparisons, including laws
supported on those coordinates. Order the remaining labels by
\[
 s_i=\frac{p_i}{p_i+q_i}.
\]
Equal shares form a \emph{level}. This is exactly the grouping by
likelihood ratio, with an infinite ratio allowed. Moulton and Jiang
\cite[Lemma IV.2]{moulton2018} use this ordering and the invariance of
$J$ under merging labels tied in this order. Write $i\succ j$ if
$p_i q_j>p_j q_i$. A level is \emph{interior} if it has a strictly higher
and a strictly lower level. Only interior labels can gain. Indeed, at
either extreme the benchmark already attains the bound
$\min(p_i,q_i)$, by~\eqref{eq:j} or
\cite[Lemma IV.2]{moulton2018}. At any interior label $i$, both masses
are positive and each side wins a strict comparison in the maximum
in~\eqref{eq:j}, so that bound is strict.

Let $w=(w_i)$ be a nonzero vector of nonnegative weights supported on
interior labels. Put
\[
 W=\sum_i w_i,\qquad w(F)=\sum_{i\in F}w_i,\qquad
 M=\max_{F\text{ a level}} w(F).
\]
At scale $t>0$ we prescribe the full agreement diagonal at $(p,q)$.
Allow losses of at most $tA$ with $p$ and $tB$ with $q$, where
$A,B\ge0$. Thus the requirements on one sampler are
\begin{align}
 C_i(p,q)&=J_i(p,q)+t w_i &&(i\in\labels),\label{eq:goal}\\
 C(p,z)&\ge J(p,z)-tA,\quad
 C(q,z)\ge J(q,z)-tB &&(z\in\laws).\label{eq:stars}
\end{align}

\begin{theorem}[Cost of prescribed gains]\label{thm:cost}
If \eqref{eq:goal}--\eqref{eq:stars} hold at any positive scale, then
\begin{equation}\label{eq:budget}
                 2M\le W+A+B .
\end{equation}
Conversely, there exists $r(p,q)>0$ such that whenever
\eqref{eq:budget} holds and $0<tW<r(p,q)$, one sampler satisfies
\eqref{eq:goal}--\eqref{eq:stars}. The same radius works for all
directions $w$ and all allowances $A,B$. The sampler may depend on them
and on $t$.
It can be chosen jointly Borel measurable in the input law and the
randomness.
\end{theorem}

In particular the two loss allowances may be split in any proportions.
Choosing equal allowances shows that for $0<tW<r(p,q)$
\begin{equation}\label{eq:minimax}
 \min_{S\ \mathrm{satisfying}\ \eqref{eq:goal}}
 \ \sup_{z\in\laws}
 \max\{J(p,z)-C(p,z),J(q,z)-C(q,z)\}
       = t\,\pos{M-W/2}.
\end{equation}
Indeed, for any competitor the supremum $s$ is nonnegative by taking
$z=p$. Setting $A=B=s/t$ in~\eqref{eq:budget} gives the lower bound.
The converse gives a sampler with $A=B=\pos{M-W/2}$.
For example, three interior levels receiving gains $5t,3t,t$ have
$W=9$ and $M=5$, giving a least worst loss of $t/2$.
If no level gets more than half the gains, neither endpoint has to lose.

There is a simple picture for the lossless profiles. Normalize the
interior level totals by $W$. With one interior level no profile works.
With two, the only possibility is $(1/2,1/2)$. With $k\ge3$ the
normalized totals sum to one and lie in $[0,1/2]^k$. This is half of
the hypersimplex $\Delta_{2,k}$, whose vertices before scaling are
the indicators of two-element sets~\cite[\S2]{lam2007}.

\begin{corollary}[Counting levels]\label{cor:levels}
A sampler can improve agreement at some label of $(p,q)$ while meeting or
exceeding both benchmark totals at every third law if and only if $p,q$ have
at least four levels. In that case its total agreement at $(p,q)$ can
also increase. If there are at most three levels, a sampler that improves
any label loses on at least one comparison with a single third law $z$
satisfying $J_i(p,z),J_i(q,z)\ge J_i(p,q)$ for all $i$ and
$J(p,z),J(q,z)>J(p,q)$. The loss is at least half the sum of the
positive changes in the agreement diagonal.
\end{corollary}

The cost in Theorem~\ref{thm:cost} is local in the magnitude of the gains.
No neighborhood restriction applies to the comparison law $z$.
The lower bound and the corollary follow from the next argument. We
prove attainability in Sections~\ref{sec:price}--\ref{sec:finish}.

\section{A lower bound from three draws}\label{sec:necessity}

Fix any sampler and any $p,q,z$. Define the losses
$L_p(z)=J(p,z)-C(p,z)$ and $L_q(z)=J(q,z)-C(q,z)$.
They can be negative. We refine the three-draw counting argument in
\cite[\S IV]{moulton2018} by charging the excess in every label at once.

\begin{lemma}[Three draws]\label{lem:triple}
For $d_i=C_i(p,q)$ one has
\begin{equation}\label{eq:triple}
 C(p,z)+C(q,z)+2\sum_i\pos{d_i-z_i}\le 1+C(p,q).
\end{equation}
\end{lemma}
\begin{proof}
Put $X=S_p$, $Y=S_q$ and $Z=S_z$. Pointwise,
\[
 \ind_{\{X=Z\}}+\ind_{\{Y=Z\}}
 \le 1+\ind_{\{X=Y\}}-2\ind_{\{X=Y\ne Z\}} .
\]
When $X=Y$ this is an equality. When $X\ne Y$, the third draw can
match at most one of the first two. On $\{X=Y=i\}$ at most $z_i$ of
the mass can have $Z=i$. Sum over $i$ and take expectations.
\end{proof}

For $p_a q_a>0$ use the pivot of Moulton and Jiang
\cite[Lemma IV.3]{moulton2018},
\[
 z^a_i=\frac{\max(p_i/p_a,q_i/q_a)}
             {\sum_j\max(p_j/p_a,q_j/q_a)} .
\]
Write $F_a$ for the level of $a$. The pivot identities give
\begin{align}
 J_i(p,z^a),J_i(q,z^a)&\ge J_i(p,q),\label{eq:piv1}\\
 J_i(p,z^a)+J_i(q,z^a)&=z^a_i+J_i(p,q),\label{eq:piv2}\\
 z^a_i&=J_i(p,q)\quad(i\in F_a).\label{eq:piv3}
\end{align}
In~\eqref{eq:piv2} the two summands on the left are the two
summands on the right in the order determined by which scaled weight
is larger. For a tie they coincide. These identities include zero
masses, either by the formula or by approximating the two laws by
strictly positive ones and using continuity.

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:cost}]
Summing~\eqref{eq:piv2} gives
$J(p,z^a)+J(q,z^a)=1+J(p,q)$. Subtract~\eqref{eq:triple} at $z^a$.
For \emph{arbitrary} changes $e_i=C_i(p,q)-J_i(p,q)$ this yields
\begin{equation}\label{eq:levelbound}
 L_p(z^a)+L_q(z^a)\ \ge\
 2\sum_{i\in F_a}(e_i)_+-\sum_i e_i .
\end{equation}
Now take $e_i=t w_i$ and choose $a$ in a level attaining $M$. Then
$t(A+B)\ge t(2M-W)$ as claimed.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:levels}, using Theorem~\ref{thm:cost}]
With at most three levels every strictly positive $e_i$ belongs to the
same interior level $F_a$, if any. The right side
of~\eqref{eq:levelbound} is at least $\sum_i(e_i)_+$. If there is a gain,
one of the two comparisons therefore loses at least half the sum of
the positive gains. Equation~\eqref{eq:piv1} supplies the cellwise
guarantee. Moreover $z^a_a=J_a(p,q)<\min(p_a,q_a)$, so neither
$J(p,z^a)$ nor $J(q,z^a)$ can equal one. Since the two sum to
$1+J(p,q)$, both strictly exceed $J(p,q)$.

With at least four levels choose one label from each of two
different interior levels, give them weight one each and put all other
weights equal to zero. Now $2M=W$, so $A=B=0$ is feasible at all small
positive scales.
\end{proof}

\begin{corollary}[Dependence on the input pair]\label{cor:radius}
No common positive radius works for all pairs in Theorem~\ref{thm:cost},
even for four labels with strictly positive probabilities and a
prescribed diagonal realizable by a coupling of the two inputs.
\end{corollary}
\begin{proof}
In the opening example put $p=(.40,.25+u,.25-u,.10)$ with $0<u<.15$
and $q$ uniform. Two equal increases $t$ at labels 2 and 3 cost no
endpoint loss for all sufficiently small $t$. Yet any such lossless
increase must satisfy
\begin{equation}\label{eq:gap}
 t\ \le\ z^2_3-J_3(p,q)
 =\frac{.25+u}{1.15+3u}-\frac{.25-u}{1.15-u}<2u.
\end{equation}
Indeed, the term with $i=2$ at the pivot $z^2$ already consumes the
entire allowance $\sum_i e_i=2t$ in~\eqref{eq:triple} after
multiplication by two. The term with $i=3$ must vanish. The difference
of fractions has numerator $1.3u+2u^2$ over a common denominator
greater than one. Thus $t=2u$ fails for arbitrarily small total
gain $4u$.

To see that the two inputs themselves allow these gains, let
$0<u\le .001$ and set $a=J_2(p,q)+2u$, $b=J_3(p,q)+2u$.
The two fractions in~\eqref{eq:gap} are $J_2(p,q)$ and $J_3(p,q)$.
Their numerators lie in $[.249,.251]$ and their denominators in
$[1.14,1.16]$, so $.20\le a,b\le .24$. The nonnegative matrix
\begin{equation}\label{eq:pairtable}
 \begin{pmatrix}
 .25 & .25-a & .25-b & a+b-.35\\
 0   & a     & 0     & .25+u-a\\
 0   & 0     & b     & .25-u-b\\
 0   & 0     & 0     & .10
 \end{pmatrix}
\end{equation}
has row sums $p$, column sums $q$ and exactly the desired diagonal.
\end{proof}

\section{A transportation test}\label{sec:price}

We use the transportation test and the four-entry perturbation
from the four-label construction in~\cite{blame2026}. The key question for several simultaneous
perturbations is which of them a single test can penalize.

Let $H$ be a nonnegative matrix with row sums $p$ and column sums $q$. We want $H$ as the law of $(S_p,S_q)$.
To extend it to a third input $z$, choose a nonnegative table $T_{ijk}$
such that
\[
 \sum_kT_{ijk}=H_{ij},\qquad
 \sum_{i,j} T_{ijk}=z_k .
\]
The two agreements are $\sum_{i,j}T_{iji}$ and $\sum_{i,j}T_{ijj}$.
Only these two sums are constrained. There is no prescribed comparison
between two different third laws.

For $0\le\theta\le1$ and prices $g_i\in[0,1]$ with $\min_i g_i=0$ put
\[
 c_{ij,k}=\theta\ind_{\{i=k\}}+(1-\theta)\ind_{\{j=k\}},
 \qquad f_{ij}=\max_k(c_{ij,k}-g_k).
\]
Then $f_{ii}=1-g_i$ and
$f_{ij}=\max(0,\theta-g_i,1-\theta-g_j)$ when $i\ne j$.
We need three facts about these tests.

\begin{enumerate}[label=(\roman*)]
\item A table attaining respective lower bounds $a,b$ exists if and
only if every such test satisfies
\begin{equation}\label{eq:dual}
   \sum_{i,j}H_{ij} f_{ij} + \sum_k z_k g_k
       \ge \theta a+(1-\theta)b .
\end{equation}
Indeed, the attainable pairs of agreements form a compact convex set.
If it misses $[a,\infty)\times[b,\infty)$, strong separation
\cite[Corollary~11.4.2]{rockafellar1970} gives a nonnegative normal,
which we normalize to $(\theta,1-\theta)$. Thus feasibility is
equivalent to the maximum weighted agreement being at least
$\theta a+(1-\theta)b$ for every $\theta$. By finite transport duality
\cite[\S2.5, Proposition~2.4]{peyre2019}, this maximum is the minimum
of the left side of~\eqref{eq:dual} over row and column prices
satisfying $f_{ij}+g_k\ge c_{ij,k}$. For fixed $g$ take the smallest
such $f$, as above. Shifting the two sets of prices by opposite
constants makes $\min_k g_k=0$ without changing the objective.
Then $f_{ij}\ge0$, so capping each $g_k$ at one preserves feasibility
and cannot increase the objective.
\item Let $H^0$ be the shared-clock pair table. With $H=H^0$,
$a=J(p,z)$ and $b=J(q,z)$, the difference between the two sides
of~\eqref{eq:dual} is called the \emph{slack}. It is nonnegative. A
test with zero slack is \emph{tight}. In a tight test every triple of
strict winners $i,j,k$ for $p,q,z$ at positive clocks satisfies
\begin{equation}\label{eq:strict}
                     f_{ij}=c_{ij,k}-g_k .
\end{equation}
In fact the slack is the mean of the nonnegative quantity
$f_{ij}+g_k-c_{ij,k}$ at the three clock winners. Every strict
triple persists on an open set of positive clock vectors, which
has positive probability. Zero mean therefore forces equality
at every such triple.
\item If $p\ne q$ and one $H$ admits a table for every $z$ distinct
from $p,q$, a single sampler realizes that $H$ and both endpoint
projections of the chosen tables. Draw $(i,j)$ with law $H$ and an
independent uniform variable on $[0,1]$. Return $i$ at $p$ and $j$ at
$q$. At every other input $z$, use the same uniform variable to
sample $k$ with probabilities $T_{ijk}/H_{ij}$ on each positive-mass
row. The choice on a null row is immaterial.
\end{enumerate}

Choose a highest label $h$ and a lowest label $\ell$ in the share
ordering. For each interior label $a$ consider the move
\[
 D^a=\mathbf e_{aa}+\mathbf e_{h\ell}
                 -\mathbf e_{ha}-\mathbf e_{a\ell},
 \qquad \mathbf e_{ij}\text{ the unit matrix at }(i,j).
\]
The move replaces two outcomes involving $a$ by one agreement at $a$
and one outcome at the extremes. Use the same $h,\ell$ for all moves
and put
\begin{equation}\label{eq:shift}
               H^t=H^0+t\sum_{a:w_a>0}w_a D^a.
\end{equation}
The row and column sums are unchanged. Every subtracted entry has
positive mass. For $i\succ j$ choose clocks with
\[
             p_j/p_i<E_j/E_i<q_j/q_i
\]
and set the other clocks sufficiently large. The right endpoint is
infinite if $q_i=0$. This gives an open set of positive clock vectors
with winners $i,j$, so $H^0_{ij}>0$. It suffices to keep $tW$ below
the minimum of $H^0_{ha}$ and $H^0_{a\ell}$ over \emph{all} interior
labels $a$, including those with $w_a=0$. This minimum depends only
on the pair once the extreme labels are fixed, and no entry loses
more than $tW$. Then $H^t$ is a coupling and has exactly the
diagonal~\eqref{eq:goal}.

The effect of the move on the left side of~\eqref{eq:dual} is
\[
 \Delta_a=f_{aa}+f_{h\ell}-f_{ha}-f_{a\ell}.
\]
For later use let $\alpha=\theta-g_h$, $\beta=1-\theta-g_\ell$ and
$m=\min(\theta,1-\theta)$. We record two identities. First,
\begin{equation}\label{eq:negative}
 \Delta_a<0 \quad\Longleftrightarrow\quad
          1-g_a<\min(\alpha,\beta).
\end{equation}
In this case $g_a>\max(\theta,1-\theta)$ and
$\Delta_a=1-g_a-\min(\alpha,\beta)$. Therefore every $\Delta_a$
is at least $-m$. Second, when $\alpha=\beta\ge0$ and either
$\theta-g_b=\alpha$ or $1-\theta-g_b=\alpha$, one has
\begin{equation}\label{eq:crossing}
                       \Delta_b=m.
\end{equation}

To check~\eqref{eq:negative}, write $u=1-g_a$, $x=\theta-g_a$ and
$y=1-\theta-g_a$. Then
\[
 \Delta_a=u+\max(0,\alpha,\beta)-\max(0,\alpha,y)-\max(0,x,\beta).
\]
If $\alpha\le\max(0,y)$ or $\beta\le\max(0,x)$, this is at least
$u-\pos{x}-\pos{y}\ge0$, since $x,y\le u$ and $x+y\le u$.
Otherwise it equals $u-\min(\alpha,\beta)$. In particular
$u<\min(\alpha,\beta)$ forces the latter case.
For~\eqref{eq:crossing}, if $\theta-g_b=\alpha=\beta\ge0$,
substitution gives $\Delta_b=1-\theta-\pos{1-2\theta}=m$.
The other case follows by interchanging the endpoints.

\section{Tight tests single out one level}\label{sec:tight}

A price test might in principle penalize several of the moves
simultaneously. We show that a tight test can penalize moves at only
one level. At all other interior levels it gives the full reward $m$,
provided it penalizes any move at all. This conclusion holds on the
boundary of the simplex as well as in its interior.

\begin{lemma}\label{lem:sign}
Fix any $z\in\laws$ and any tight test. If $\Delta_a<0$ for an
interior label $a$, then $\Delta_b=m$ for every interior label $b$
on a different level.
\end{lemma}

\begin{proof}
Write $X,Y,Z$ for the winners under $p,q,z$ with the reference clocks.
A row $(i,j)$ means $X=i,Y=j$. By~\eqref{eq:strict}, if the maximum
defining $f_{ij}$ has a unique maximizer, that label must win under
$z$ throughout the row whenever the winners are strict.

We first record how to use this observation at a boundary of a row.
For a clock vector $x>0$, winning comparisons for label $i$ under $p$
are $p_i x_k>p_k x_i$ for all $k\ne i$. Suppose a row admits a
strict positive vector and that label $c$ is forced under $z$ on
that row. Then every \emph{nonnegative} vector $x$ satisfying the
weak row comparisons obeys
\begin{equation}\label{eq:boundary}
                    z_c x_k\ge z_k x_c\qquad(k\in\labels).
\end{equation}
In fact adding a small positive multiple of the strict vector to $x$
makes every row comparison strict. Within this open set one can avoid
ties between all positive coordinates of $z$, since they occur on
finitely many hyperplanes. Take a sequence of these strict vectors
converging to $x$. In particular $z_c>0$ whenever $c$ is forced, by
considering a strict realization.

\paragraph{The two extremes fix a ratio.}
Since $\Delta_a<0$,~\eqref{eq:negative} gives $\alpha,\beta>0$ and
$g_a>\max(\theta,1-\theta)$. Row $(h,a)$ forces $Z=h$ and row
$(a,\ell)$ forces $Z=\ell$. Thus $z_h,z_\ell>0$.
For every interior label $c$ define
\[
 r_c=p_c/q_c,\qquad x^c_i=\max(p_i,r_c q_i).
\]
The vector $x^a$ satisfies the weak comparisons of both rows.
Indeed all coordinates dominate both $p$ and $r_a q$, with equality
to $p$ at $h$, to $r_a q$ at $\ell$ and to both at $a$.
Applying~\eqref{eq:boundary} twice yields
\begin{equation}\label{eq:equal}
         \frac{z_h}{p_h}=\frac{z_\ell}{r_a q_\ell}=\lambda>0,
             \qquad z_k\le \lambda x^a_k\quad(k\in\labels).
\end{equation}
This argument uses only $\Delta_a<0$ at the specified label. Applying
it to any other negative move would give the same ratio $r_a$.

\paragraph{The price of a different level.}
Let $b$ be interior with $r_b\ne r_a$. Then $g_b<1$. Otherwise
\eqref{eq:negative} would give $\Delta_b<0$ since $\alpha,\beta>0$,
contradicting~\eqref{eq:equal} applied to $b$. Now $f_{bb}=1-g_b>0$,
so row $(b,b)$ forces $Z=b$. It is a strict row since $p_b,q_b>0$.
Apply~\eqref{eq:boundary} with $x=x^b$ and $k=h,\ell$. This gives
\[
 z_b\ge z_h\,\frac{p_b}{p_h},\qquad
 z_b\ge z_\ell\,\frac{q_b}{q_\ell}.
\]
Together with~\eqref{eq:equal} the two lower bounds force
\begin{equation}\label{eq:other}
                 z_b=\lambda\max(p_b,r_a q_b).
\end{equation}
In particular positivity of $z_b$ has been deduced from tightness.
Nothing requires $z_a$ to be positive.

\paragraph{Rows crossing the level of $a$.}
Consider $(h,\ell)$ and one more row, $(b,\ell)$ if $r_b>r_a$ or
$(h,b)$ if $r_b<r_a$. In either row $(i,j)$,
\[
             \frac{p_j}{p_i}<\frac{z_j}{z_i}
                    =\frac{r_a q_j}{p_i}<\frac{q_j}{q_i}.
\]
These comparisons use~\eqref{eq:equal} and~\eqref{eq:other} and
allow $q_i=0$ with the earlier convention. Taking $E_j/E_i$ just
below or just above $z_j/z_i$ and all other clocks large realizes
both possible endpoint winners under $z$ while staying on the same
row. By~\eqref{eq:strict},
$\theta-g_i=f_{ij}=1-\theta-g_j$.
The first row gives $\alpha=\beta$, and the second gives one of
the two equalities at $b$ in~\eqref{eq:crossing}. Thus $\Delta_b=m$.
\end{proof}

\section{One scale and one sampler}\label{sec:finish}

\begin{proof}[Proof of attainability in Theorem~\ref{thm:cost}]
Test $H^t$ with the targets $a=J(p,z)-tA$ and $b=J(q,z)-tB$.
The left side of~\eqref{eq:dual} minus the right side equals the
reference slack plus $t$ times
\begin{equation}\label{eq:slope}
  R(\theta,g)=\sum_{i:w_i>0}w_i\Delta_i+\theta A+(1-\theta)B .
\end{equation}
At a tight test, if all moves in this sum have nonnegative change,
then $R\ge0$. Otherwise select $a$ of positive weight with
$\Delta_a<0$. Applying Lemma~\ref{lem:sign} off its level and the
bound $\Delta_i\ge-m$ on its level gives
\[
 R(\theta,g)\ \ge\
       m\bigl(W-2w(F_a)+A+B\bigr)\ \ge\ 0 .
\]
Here $\theta A+(1-\theta)B\ge m(A+B)$ uses the nonnegativity of
each allowance. This is why the theorem can charge the full loss to
either endpoint.

It remains to obtain one positive range of $t$ valid for every $z$
and every test. We apply the finite polytope argument
of~\cite[supplementary material]{blame2026} with the additional
term $\theta A+(1-\theta)B$ in the slope. Choose a coordinate where
$g$ vanishes and, for each row, a term attaining the maximum in
$f_{ij}$. This covers the test domain by finitely many compact
polytopes. On each polytope the slack and the slope are affine in
$(\theta,g)$, so it suffices to check the vertices
\cite[Theorem 19.1]{rockafellar1970}.

Divide these vertices into two classes, depending only on $p,q$.
If a vertex is tight at even one $z$, its slope is nonnegative by the
argument above and is independent of $z$. At every remaining vertex
the reference slack is positive throughout the simplex. By continuity
in~\eqref{eq:j} and compactness it has a positive minimum there.
Each move costs at most $m\le1/2$, so $tR\ge-tW/2$.
Take $r(p,q)$ to be the minimum of the positive entry bound
for~\eqref{eq:shift} and twice each of the positive slack minima,
omitting the latter if the second class is empty. For $tW<r(p,q)$
every test passes, uniformly in the direction, allowances and third law.

The criterion~\eqref{eq:dual} now gives an extension for each $z$.
Since $w$ has a positive interior entry, $p\ne q$. Use the common
sampler construction of Section~\ref{sec:price} for $z$ other than
$p,q$. For $z=p$ or $z=q$, the two relevant agreements are one and
$J(p,q)+tW$, so the requirements at the inputs themselves hold too.
\end{proof}

\paragraph{A measurable choice of tables.}\label{sec:selection}
We justify the last measurability assertion of Theorem~\ref{thm:cost}.
For fixed $p,q,H^t$, let $K_z$ be the set of extensions satisfying
the two lower bounds for $z$. The graph of $z\mapsto K_z$ is compact.
All constraints are closed by~\eqref{eq:j}, and all table entries
belong to $[0,1]$. Thus Borel selection is a special case of
\cite[Theorem 2.2 and Corollary 2.3(iv)]{feinberg2020}, which credits
the compact case to~\cite[Theorem 2]{himmelberg1976}.

Here is a direct argument. Each $K_z$ is nonempty, compact and convex,
so it contains a unique minimizer $T(z)$ of $\sum_{ijk}T_{ijk}^2$.
For each closed set of tables $F$, let $v_F(z)$ be the minimum of
this objective on $K_z\cap F$, with empty minimum $+\infty$. Each
finite sublevel set of $v_F$ is a projection of a compact set and is
therefore closed. In particular $v_F$ is Borel. By uniqueness,
$T(z)\in F$ exactly when $v_F(z)$ equals the unrestricted minimum.
This proves Borel measurability of $T$. For each positive-mass row
of $H^t$ use the cumulative probabilities of that conditional row
of $T(z)$ as cutoffs for the common uniform variable. All these
comparisons are Borel in the input and the noise. Use the input law
itself on zero-mass rows and retain the two designated coordinate
projections when the input is $p$ or $q$.

\paragraph{Scope.}
The result is an existence statement about a family of random variables
on a shared probability space. It puts no running-time or precision
constraint on the sampler. The table $H^t$ and the choice of extensions
can depend on the designated pair $p,q$. The only input needed at a
draw is the law to sample and the shared randomness. There is no
performance guarantee between two other laws.

\section{When the targets are lower bounds}\label{sec:targets}

Suppose we request a sufficiently small gain $t$ on just one interior label. If all
other diagonal entries must stay fixed, the least worst loss is $t/2$.
What if the sampler may change them? With two different interior
levels, an extra gain of $t$ at the second level can prevent all endpoint losses.
We show that no smaller extra gain suffices, even if other diagonal
entries can decrease.

Call $z$ \emph{closer} if both reference totals strictly exceed $J(p,q)$
and $J_i(p,z),J_i(q,z)\ge J_i(p,q)$ at every label $i$. For a sampler
with changes $e_i=C_i(p,q)-J_i(p,q)$ write
\[
 P=\sum_i (e_i)_+,\qquad N=\sum_i (-e_i)_+,\qquad
 P(F)=\sum_{i\in F}(e_i)_+ .
\]
For each level $F$ with $P(F)>0$, choose a label $a$ there with
$e_a>0$. The pivot $z^a$ is closer by the proof of
Corollary~\ref{cor:levels}, regardless of how many levels there are.
Thus even the aggregate condition
\begin{equation}\label{eq:close}
 L_p(z)+L_q(z)\le D\qquad\text{at every closer }z
\end{equation}
implies $2P(F)\le P-N+D$ by~\eqref{eq:levelbound}.

\begin{corollary}[Removing decreases]\label{cor:repair}
Suppose $P>0$ and~\eqref{eq:close} holds. For any $a,b\ge0$ with
$a+b\ge(D-N)_+$ and any $s>0$ such that $sP<r(p,q)$, there is
a jointly measurable sampler with diagonal changes exactly $s(e_i)_+$
and losses at most $sa$ and $sb$, respectively, at \emph{every} third law.
In particular if $P<r(p,q)$ one can keep all the positive changes
while eliminating every decrease.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:cost} with weights $(e_i)_+$ and scale $s$.
The preceding bound gives $2P(F)\le P+a+b$ at every level with a
positive gain. The other levels satisfy this inequality automatically.
\end{proof}

Return to the profile $w$ of Section~\ref{sec:result}, and require only
\begin{equation}\label{eq:demand}
       e_i\ge t w_i\quad\text{when }w_i>0.
\end{equation}
At the other labels the changes are unrestricted. Count the extra
agreement by $E=\sum_i(e_i-t w_i)_+$. In particular, $P=tW+E$.

\begin{corollary}[Least extra agreement]\label{cor:extra}
Let $0<tW<r(p,q)/2$ and $A,B\ge0$. Impose~\eqref{eq:demand} and
the two endpoint guarantees~\eqref{eq:stars}.
If there are at most three levels, feasibility is equivalent to
$W\le A+B$, and then $E=0$ is possible. With four or more levels
the requirements are always feasible and
\begin{equation}\label{eq:extra}
                   \min E=t\,\pos{2M-W-A-B}.
\end{equation}
All extra agreement can go to a single label.
Both conclusions hold unchanged if~\eqref{eq:stars} is weakened to
\eqref{eq:close} with $D=t(A+B)$.
\end{corollary}
\begin{proof}
Under the weaker condition take a level $F$ with $w(F)=M$.
Then $2tM\le2P(F)\le tW+E-N+t(A+B)$. This proves the lower bound
in~\eqref{eq:extra}. With at most three levels, $P(F)=P$, so
$tW\le \sum_i |e_i|=P+N\le t(A+B)$. Conversely $W\le A+B$ makes the exact
profile feasible by Theorem~\ref{thm:cost}.

With at least four levels, put $d=(2M-W-A-B)_+$ and choose one label
in a different interior level $G$. Increase its weight by $d$.
If $d>0$, the new mass of $G$ is at most $W-M+d\le M$, and the
other levels still have mass at most $M$. Since $2M\le W+d+A+B$
and $d\le W$, the new profile meets the budget and its total gain
is at most $2tW<r(p,q)$. Theorem~\ref{thm:cost} attains it under
the stronger guarantees. If $d=0$ the original profile already works.
\end{proof}

\paragraph{Formal verification.}
The Lean proofs cover Theorem~\ref{thm:cost}, the exact minimum
in~\eqref{eq:minimax} and Corollaries~\ref{cor:levels},
\ref{cor:radius}, \ref{cor:repair} and~\ref{cor:extra} on any finite
label set. For every sampler with the prescribed diagonal, the proof
of~\eqref{eq:minimax} gives a third law witnessing the lower bound.
This direction allows any probability space and requires measurability
only in the randomness for each fixed input. The construction attaining
the minimum is jointly Borel measurable in the input and the randomness.
For each fixed pair, one radius works for all admissible gain profiles.

\paragraph{Use of AI.}
Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon assisted substantially with
the mathematical argument, the search and comparison of sources, the
Lean formalization and the writing of this paper under the author's
direction.

{\small\raggedright\setlength{\bibsep}{3pt}
}
\end{document}